\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{%
  \DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}%
  \DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\OB}{\mathrm{OPT}_{\mathrm{B}}}
\newcommand{\OD}{\mathrm{OPT}_{\mathrm{D}}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Lmenu}{0.890560178}            % cert_lower_N16.json : 167-piece menu, explicit ex-post rule
\newcommand{\LmenuLong}{0.890560178584020343406716757819\ldots}
\newcommand{\Lfine}{0.892190753}            % cert_lower_N32_s9992.json : 625-piece menu
\newcommand{\LfineLong}{0.892190753703993043166664489137\ldots}
\newcommand{\Lpl}{0.892506228}              % cert_lower_PL24b_s.json : 538-piece menu (direct primal construction); called \Lbest in v1.4
\newcommand{\LplLong}{0.892506228300857865917254637724\ldots}
\newcommand{\GapOwnPl}{0.008029}            % \Lpl - \Ustream (called \GapOwnBest in v1.4)

\newcommand{\Lbest}{0.893600608274}         % cert_lower_env32.json : exact revenue 0.89360060827462585..., rounded DOWN
\newcommand{\LbestLong}{0.893600608274625856134591325400\ldots}
\newcommand{\GapJpwRound}{0.001650}         % \Lbest - 0.89195 (largest value that rounds to 0.8919), truncated
\newcommand{\GapOwnBest}{0.009124}          % \Lbest - \Ustream, truncated
\newcommand{\GapFangBest}{0.011248}         % \Lbest - 0.882352 (Fang's headline bound, rounded up), truncated

\newcommand{\UbicRT}{0.894537330}           % cert_upper_N32.json (Theorem 4.1; exact rational, denominator 3276800000000); called \Ubic in v1.4
\newcommand{\Ubic}{0.893926593180}          % cert_upper_rt1_N64.json (Theorem 4.2), rounded UP
\newcommand{\UbicExact}{140602495705489729/157286400000000000}   % exact value of the bound of cert_upper_rt1_N64.json
\newcommand{\UbicLong}{0.893926593179637457529703776041\ldots}
\newcommand{\Width}{0.00033}                % \Ubic - \Lbest = 0.000325984905..., rounded up

\newcommand{\Ustream}{0.884476380}          % stream_bound.json (60,004 boxes), rounded up
\newcommand{\Ujpw}{0.8919}                  % Jiang, Parkes, Wang, Table 2, as printed

\newcommand{\GapOwn}{0.006083}              % \Lmenu - \Ustream
\newcommand{\GapOwnFine}{0.007714}          % \Lfine - \Ustream
\newcommand{\Rsep}{5/6}
\newcommand{\Rkstz}{0.880833}
\newcommand{\Urecheck}{0.884473}            % stream_recheck.py 15000 (floating point, padded): 0.884472053, rounded up

\title{Bayesian auctions earn strictly more than dominant-strategy auctions\\
for two bidders and two uniform items: a certified gap}
\author{Tohid Atashbar\thanks{International Monetary Fund. The views expressed in this paper are
those of the author and do not necessarily represent the views of the IMF, its Executive Board, or
IMF management.}}
\date{Version v1.5, 3 December 2026}
\hypersetup{pdfauthor={Tohid Atashbar},
  pdftitle={Bayesian auctions earn strictly more than dominant-strategy auctions for two bidders and two uniform items: a certified gap}}

\begin{document}
\maketitle

\begin{abstract}
Two additive bidders compete for two items; the four values are independent and uniform on
$[0,1]$. This is the standard benchmark of multi-item auction design, and its revenue-optimal
dominant-strategy auction is unknown. We study the same benchmark under Bayesian incentive
compatibility and prove three things. (i) The optimal Bayesian revenue $\OB$ satisfies
$\Lbest\le\OB\le\Ubic$, an interval of width less than $\Width$. The upper bound comes from a dual
vector field that is quadratic in one coordinate on each cell of a grid (an order-one
Raviart--Thomas field); the lower bound from a menu of $1119$ entries, found on a triangulation
adapted to the solution of a linear programme. (ii) It strictly exceeds the optimal dominant-strategy revenue $\OD$:
$\OB-\OD\ge\GapOwnBest$, with the same participation condition (ex post, for every realisation,
with nonnegative payments) on both sides. The upper bound on $\OD$ used here, $\OD\le\Ustream$, is
obtained from a dual witness published by J.~Fang, through a duality inequality that we re-prove
and an evaluation that we carry out ourselves. The gap also follows, with a smaller margin, from
the upper bound published by Jiang, Parkes and Wang alone. (iii) All bounds in (i) and (ii) are
certificates in exact rational arithmetic that short independent programs verify: a finite menu
with exact cell areas, an explicit ex-post allocation rule obtained by an exact maximum flow, a
revenue-preserving passage from interim to ex-post participation, and a duality inequality
stated on the continuum for the upper bound. Strict gaps between the two notions were known for
finitely supported distributions (Yao; Zuo) and for one family that is uniform on two separated
intervals (Yao). For the present instance the strict gap was certified earlier, with a proof
checked in Lean, in a public repository of J.~Butler (files of 26 November 2026, commit
\texttt{5472caf}); its statements are quoted from there and are not verified in this note. Our certificate of
the gap was obtained independently of it; on the Bayesian side the two constructions are of the
same kind. What this note adds is the upper bound in
(i), which that repository does not have, hence a bracket for $\OB$, and a higher certified lower
bound. As a by-product we reconcile a
published numerical value of the Bayesian benchmark, $\Rkstz$, with ours: it agrees, to the
printed precision, with the value of a five-level restriction of the supply constraint in our
programme; that the published computation used five levels is our inference. The results have
not yet been peer reviewed.
\end{abstract}

\section{Introduction}

Myerson's theorem gives the revenue-optimal auction for one item, and there the Bayesian and the
dominant-strategy optimum coincide. With several items and several bidders neither optimum is
known in general, and the two can differ. The smallest standard instance is the one of this
paper: two additive bidders, two items, four independent $U[0,1]$ values. For dominant-strategy
auctions it is an explicit open problem \cite{GK18,JPW26,bench}; the best published bounds are a
strategy-proof mechanism with revenue about $0.876$ (\cite{GemNet}, as reported in
\cite{JPW26}) and the upper bound $\Ujpw$ of Jiang, Parkes and Wang \cite{JPW26}; a preprint of
Fang \cite{Fang26} claims an explicit mechanism with revenue $0.876514$ and an upper bound
$0.882352$, and a public repository of Butler \cite{Butler26} states the upper bound
$0.8817556131$ (see below).

We do not improve these bounds. We determine, to within $\Width$, what a seller can earn when
truthful bidding is only required to be a Bayes--Nash equilibrium, and show that this is strictly
more.

\begin{theorem}[Bayesian benchmark]\label{thm:bracket}
For two additive bidders and two items with i.i.d.\ $U[0,1]$ values,
\[
\Lbest\ \le\ \OB\ \le\ \Ubic .
\]
The lower bound is attained by an explicit auction that is Bayesian incentive compatible,
individually rational ex post for every realisation of its randomness, and has nonnegative
payments.
\end{theorem}

\begin{theorem}[Separation]\label{thm:sep}
In the same instance $\OD\le\Ustream$, hence
\[
\OB-\OD\ \ge\ \GapOwnBest ,
\]
and already the simplest auction of Section~\ref{sec:lower}, with $167$ menu entries and
revenue at least $\Lmenu$, gives $\OB-\OD\ge\GapOwn$. Both optima are taken over randomised auctions that may withhold items, are
individually rational ex post and have nonnegative payments; they differ only in the incentive
requirement.
\end{theorem}

Selling the items separately by two optimal single-item auctions earns $\Rsep$ under either
requirement, so the Bayesian optimum is between $1.0723$ and $1.0728$ times that value.

\paragraph{What is used from others, and what is conditional.} The bound $\OD\le\Ustream$ rests on
a polynomial dual witness (32 rational coefficients) taken from Fang's public repository
\cite{Fang26}. The duality inequality in which it is used is elementary and is re-proved in
Section~\ref{sec:stream}; the integral is evaluated by our own programs. Nothing else of that
preprint is used in Theorem~\ref{thm:sep}. Two further comparisons are stated separately because
they rest on numbers we did not verify: with Fang's headline bound $\OD\le 0.882352$ the gap would
be at least $\GapFangBest$; and against the published bound $\Ujpw$ of \cite{JPW26}, which we did
not recompute, our best auction is ahead by $\GapJpwRound$ even if the printed value has been
rounded down (Section~\ref{sec:sep}).

\paragraph{Earlier certification of the separation.} The public repository of J.~Butler
\cite{Butler26}, whose files were committed on 26 November 2026, before version~1.0 of this
note (28 November 2026), treats the same instance. With
the same participation condition on both sides (ex post, with nonnegative payments), it states the
strict separation $\OB>\OD$ with a proof checked in Lean~4: an explicit Bayesian auction with
revenue $62105/69984\approx0.887417$, and $\OD\le 2324277/2621440\approx0.886641$, a margin of
about $7.76\times10^{-4}$. It also states, with exact rational certificates checked by a Python
program, $\OB\ge 0.8911490551$ and $\OD\le 0.8817556131$. The strict separation for this instance
was therefore certified there first. The statements of that repository are quoted from its
files and description at commit \texttt{5472caf}; they are not verified in this note. Relative to it, this note
adds: the certified upper bound $\OB\le\Ubic$, which that repository does not have, and hence
the bracket of Theorem~\ref{thm:bracket}; a higher certified lower bound ($\Lbest$ against
$0.8911490551$); and a certificate of the separation obtained independently. On the Bayesian
side the two constructions are of the same kind: a finite menu with exact cell areas, an explicit
ex-post allocation rule, and payments proportional to the value of the items received, as in
Proposition~\ref{prop:E}; neither uses Border's theorem. They differ in the allocation rule (an
exact maximum flow here, a priority-tier rule there). On the dominant-strategy side the dual
witnesses differ (Fang's polynomial witness here, a Raviart--Thomas finite-element flux
constructed there). Its upper bound on $\OD$ is lower than the one used here, and the margin
between its two exact-rational bounds, $0.0093934420$ as stated there, is larger than our
$\GapOwnBest$.

\paragraph{Related work.} Yao \cite{Yao17} computed both optima exactly for two items and i.i.d.\
values on two points and showed that they coincide exactly when selling separately is optimal;
the gap is $2\%$ for values $\{1,2\}$ with equal probabilities. For two bidders and values
uniform on $[a,a+1]\cup[2a,2a+1]$ he shows (Corollary~3 in the numbering of the arXiv version)
that for $a\ge6$ the dominant-strategy optimum lies in $[25a/8,\,25a/8+5/4)$ and the Bayesian
optimum in $[51a/16,\,51a/16+3/2)$, and that the Bayesian optimum is strictly larger for every
$a\ge20$; the relative gap tends to $2\%$ as $a\to\infty$. Zuo \cite{Zuo17} gives, for finite
supports, a necessary and sufficient condition for the two optima to coincide, and for i.i.d.\
values and at least three bidders shows that this happens only when selling separately is
optimal. Tang and Wang \cite{TW17} separate the two notions for items that are negatively
correlated within a bidder. Liu, Liu and Wang \cite{LLW26} solve the dominant-strategy problem for
i.i.d.\ two-point values with any numbers of bidders and items. None of these covers values
uniform on $[0,1]$; for that case the strict separation was certified earlier by Butler
\cite{Butler26}, as described above. In the other direction, Cai, Devanur and Weinberg \cite{CDW21} bound the
size of any such gap from above: for additive bidders whose values are independent across
bidders and items, the optimal Bayesian revenue is at most six times the revenue of selling the
items separately plus twice that of the best VCG auction with per-bidder entry fees (Theorem~37
of the journal version), hence at most eight times the better of these two dominant-strategy
auctions. That is a bound on the ratio of the two optima for general distributions; it is not a
separation and does not concern the uniform benchmark in particular. Kolesnikov, Sandomirskiy, Tsyvinski and Zimin \cite{KSTZ22} study exactly our
Bayesian problem: they prove a strong duality theorem and the reduction to a single-bidder
problem with a majorisation constraint that we use, and report a numerical value; Section
\ref{sec:kstz} reconciles that value with ours. For one bidder the optimum is due to Manelli and
Vincent \cite{MV06}, with duality proofs in \cite{DDT17,GK18}; our upper bound is a two-bidder
version of the relaxation of \cite{GK18}.

\section{The model and the two problems}\label{sec:model}

Bidder $b\in\{1,2\}$ has type $x_b=(x_{b1},x_{b2})$, uniform on $X=[0,1]^2$; the two types are
independent; a bidder who receives a set of items values it at the sum of the corresponding
coordinates. A (direct) auction consists of allocation probabilities $a_{b,i}(x_1,x_2)\in[0,1]$
with $a_{1,i}+a_{2,i}\le1$ for each item $i$ (the seller may keep an item) and of payments. Revenue
is the expected sum of payments.

\emph{Problem (D).} The auction is dominant-strategy incentive compatible (truthful reporting is
optimal for each bidder whatever the other reports, in expectation over the auction's own
randomness), individually rational at every profile, and payments are nonnegative. This is the
benchmark of \cite{JPW26,bench}. Its value is $\OD$. Whether individual rationality in (D) is
required for every realisation or only in expectation over the auction's own randomness does not
matter below: Theorem~\ref{thm:stream} holds under the weaker requirement, and the argument of
Proposition~\ref{prop:E}, applied profile by profile, shows that the two versions have the same
value.

\emph{Problem (B).} Truthful reporting is a Bayes--Nash equilibrium, the auction is individually
rational ex post for every realisation of its randomness, and payments are nonnegative. Its
value is $\OB$.

Every auction feasible for (D) is Bayesian incentive compatible with nonnegative interim utility,
so by Proposition~\ref{prop:E} below it can be turned into an auction feasible for (B) with the
same revenue; hence $\OD\le\OB$. The usual Bayesian problem asks for individual rationality only
at the interim stage; Proposition~\ref{prop:E} shows that this makes no difference to the value
when payments are nonnegative, and our upper bound holds for that weaker requirement.

\paragraph{Reduced forms.} Averaging an auction with its mirror image (bidders exchanged)
preserves feasibility in either problem and the revenue, so we consider symmetric auctions. For
such an auction let $q_i(x)$ and $p(x)$ be a bidder's interim probability of receiving item $i$
and interim payment, and $u(x)=q(x)\cdot x-p(x)$.

\begin{lemma}\label{lem:reduced}
\textup{(a)} Bayesian incentive compatibility and interim individual rationality hold if and only
if $u$ is convex, $u\ge0$ and $q(x)\in\partial u(x)$ for all $x$; then $q=\nabla u$ almost
everywhere and the revenue is $2\int_X (x\cdot\nabla u-u)\dd x$.

\textup{(b)} For every measurable $A\subseteq X$ and each item $i$,
$2\int_A q_i\dd x\le 1-(1-|A|)^2$. Consequently, for every $t\in[0,1]$,
\begin{equation}\label{eq:thr}
\int_X (q_i(x)-t)^+\dd x\ \le\ \tfrac12(1-t)^2=\int_0^1 (s-t)^+\dd s .
\end{equation}
\end{lemma}
\begin{proof}
(a) is the standard envelope argument \cite{RC98}. (b) $2\int_Aq_i$ is the probability that item
$i$ goes to a bidder whose type lies in $A$ (the auction is symmetric and the two bidders cannot
both receive it). That can happen only if some bidder's type lies in $A$, an event of probability
$1-(1-|A|)^2$. For
\eqref{eq:thr} take $A=\{q_i>t\}$ and $\alpha=|A|$:
$\int (q_i-t)^+=\int_A q_i-t\alpha\le \alpha-\alpha^2/2-t\alpha\le (1-t)^2/2$.
\end{proof}

Part (b) is the easy direction of Border's theorem \cite{Border91}. Its converse (a function
satisfying the inequality for all $A$ is the interim allocation of a feasible rule) is not needed
below: for our auctions the rule is constructed explicitly.

\begin{proposition}[Ex-post participation at the same revenue]\label{prop:E}
Let an auction be Bayesian incentive compatible, and for a given bidder let $q$ be her interim
allocation, $p$ her interim payment and $u=q\cdot x-p\ge0$. Charge this bidder, when she reports
$x$, instead the amount
\[
\rho(x)\cdot(\text{sum of the reported values of the items she actually receives}),\qquad
\rho(x)=\frac{p(x)}{q(x)\cdot x},
\]
and the amount $p(x)$ if $q(x)\cdot x=0$. The new auction has the same interim allocation and
interim payment for every report, hence the same incentives and revenue; a truthful bidder's
realised utility is $(1-\rho(x))$ times the value of what she receives, which is nonnegative; and
payments are nonnegative if $p\ge0$.
\end{proposition}
\begin{proof}
For a report $x$ the expected payment is $\rho(x)\sum_i x_iq_i(x)=p(x)$, whatever the true type.
Since $u(x)\ge0$ we have $p(x)\le q(x)\cdot x$, so $\rho(x)\le1$; if $q(x)\cdot x=0$ then
$p(x)\le0$: she pays nothing (or is paid), and her realised utility is nonnegative whatever she
receives.
\end{proof}

\section{The lower bound: a finite menu}\label{sec:lower}

A \emph{menu} is a finite set of triples $(q^k_1,q^k_2,\pi^k)$ with $q^k\in[0,1]^2$ and
$\pi^k\ge0$, containing $(0,0,0)$. It defines
\[
u(x)=\max_k\,(q^k\cdot x-\pi^k),\qquad x\in X,
\]
a convex nonnegative function. Let $R_k$ be the cell on which piece $k$ is the maximum; the cells
are convex polygons that cover $X$ and overlap in sets of measure zero. A bidder of type $x\in R_k$
is assigned the interim allocation $q^k$ and the interim payment $\pi^k$. By
Lemma~\ref{lem:reduced}(a) no report, on or off any grid, does better than the truth: the
incentive argument takes place on the continuum.

\begin{lemma}[Explicit allocation rule]\label{lem:flow}
Fix an item $i$. Let $v_1>\dots>v_r$ be the distinct values of $q^k_i$ over the cells of positive
area and $\mu_c$ the total area of the cells with $q^k_i=v_c$. Suppose there are numbers
$\alpha(c,c')\ge0$ with
\[
\alpha(c,c')+\alpha(c',c)\le1\quad\text{and}\quad \sum_{c'}\mu_{c'}\,\alpha(c,c')=v_c
\quad\text{for all } c,c'.
\]
Then the rule ``item $i$ goes to bidder~1 with probability $\alpha(c(x_1),c(x_2))$ and to bidder~2
with probability $\alpha(c(x_2),c(x_1))$'', where $c(x)$ is the class of the cell of $x$, never
allocates the item with total probability above one and has interim allocation exactly $q_i$.
\end{lemma}
The proof is immediate. The numbers $\alpha$ solve a transportation problem; with integer data it
is a maximum-flow problem, solved in exact integer arithmetic, and the solution is then checked
against the three displayed conditions from scratch.

\begin{theorem}\label{thm:L}
There is a menu with $167$ pieces, rational entries with denominators dividing $10^5$, such that
\textup{(1)} the areas of its cells are rationals summing to exactly $1$;
\textup{(2)} for each item numbers $\alpha$ as in Lemma~\ref{lem:flow} exist and are given
explicitly; \textup{(3)} its revenue $2\sum_k|R_k|\,\pi^k$ equals a rational number
$\LmenuLong$. Consequently $\OB\ge\Lmenu$. The same holds for a menu with $625$ pieces and
revenue $\LfineLong$, for a menu with $538$ pieces and revenue $\LplLong$, and for a menu with
$1119$ pieces, rational entries with denominators dividing $10^9$, and revenue $\LbestLong$;
hence $\OB\ge\Lbest$.
\end{theorem}
\begin{proof}
The four menus, their cells and the numbers $\alpha$ are in the files listed in
Section~\ref{sec:verify}. For each menu, (1)--(3), Lemma~\ref{lem:flow} and
Proposition~\ref{prop:E} give an auction feasible for (B) with the stated revenue.
\end{proof}

The first two menus were read off from the solution of the linear programme of
Section~\ref{sec:upper}; the third was obtained by maximising revenue directly over convex
piecewise-linear interim utilities on a triangulated $24\times24$ grid. All three were then
rounded to rationals and, where the supply test failed by rounding, scaled down slightly. Since
the allocation rules are explicit, Border's theorem is not used; the supply condition
\eqref{eq:thr}, which the certificates also verify for every $t$, is the reason such rules
exist.

\paragraph{The fourth menu (new in version 1.5).} On a fixed triangulation, requiring the
piecewise-linear utility to be convex means one inequality across every interior edge. In floating
point these inequalities, rather than convexity itself, cost between $8.0\times10^{-4}$ and $8.6\times10^{-4}$ of revenue
on the uniform grids we tried: without them the optimum is higher, and the lower convex envelope of
the (non-convex) solution is almost a feasible menu. The fourth menu was found accordingly, in
three steps. First, revenue was maximised over piecewise-linear utilities on a uniform
$32\times32$ grid, each square cut along a diagonal, with the supply condition \eqref{eq:thr}
imposed at the thresholds $t=k/128$ but without the convexity inequalities. Second, the lower
convex envelope of the nodal values of that solution was computed; its faces define a new
triangulation of $X$ ($643$ nodes, $1202$ triangles), adapted to the solution. Third, revenue was
maximised over convex piecewise-linear utilities on that triangulation, with the supply condition
at the same thresholds and all allocation probabilities at most $0.99$ (a menu entry with
$q_i=1$ on a cell of positive area would violate \eqref{eq:thr} for $t$ close to $1$). The
resulting menu has one entry per triangle; it was rounded to rationals with denominator $10^9$,
and entries that coincide after rounding were merged, which leaves $1119$ entries, the null entry
among them; no scaling was needed. Unlike the first three menus, it is not symmetric in the two items. Nothing
requires that: the feasibility constraint of the model is one inequality per item, values are
additive, so the two items can be allocated by separate rules, and the explicit rule of
Lemma~\ref{lem:flow} is constructed and checked for each item separately ($377$ and $391$ value
classes). How the menu was found needs no checking; only the certificate is used.

\paragraph{How the certificate is checked.} The cells are obtained by exact half-plane clipping.
A separate verifier does not recompute them: it checks that each listed cell is a convex polygon
in $X$, that its own piece is the maximum of all pieces at each of its vertices (both sides are
affine, so this holds on the cell), and that the areas sum to $1$. Two distinct pieces agree only
on a line, so the listed cells are the true ones up to measure zero. The supply condition is
tested for \emph{every} $t$: between consecutive values of $q_i$ the difference of the two sides
of \eqref{eq:thr} is a convex quadratic, minimised exactly. No numerical integration and no
floating-point number enters; floating point was used only to propose the menus. The slack in
\eqref{eq:thr} (right side minus left side) is nonnegative for every $t\in[0,1]$. Its infimum on
$[0,1)$ is zero: for $t$ above the largest allocation probability $\bar q$ of a menu the left
side vanishes and the slack is $(1-t)^2/2$. On $[0,\bar q]$ its minimum is $1.986\times10^{-4}$
for the first menu ($\bar q=31/32$, attained at $t=0.5738$), $6.2\times10^{-6}$ for the second
($\bar q=0.98359$, at $t=0.9676$) and $5.9\times10^{-6}$ for the third ($\bar q=0.98953$, at
$t=0.9644$); the same three numbers are the least slack of the inequality of
Lemma~\ref{lem:reduced}(b) over the upper level sets $A=\{q_i\ge v\}$ (program
\texttt{slack\_profile.py}). For the fourth menu $\bar q=99/100$ for both items, and the minimum
on $[0,\bar q]$ is $1.537\times10^{-7}$ for item~1 (at $t=0.4258$) and $8.828\times10^{-7}$ for
item~2 (at $t=0.5195$), again equal to the least slack over the upper level sets (program
\texttt{verify\_cert.py}).

For the fourth menu the cells were computed by clipping each cell only against a list of
candidate neighbours found in floating point. This is safe: clipping against fewer half-planes
gives a polygon that contains the true cell, the true cells cover $X$ without overlap, and the
computed areas sum to exactly $1$, so each computed cell equals the true one up to measure zero.
The verifier described above and the second verifier, which recomputes every cell against all
pieces, check the result independently.

\section{The upper bound for the Bayesian problem}\label{sec:upper}

\begin{theorem}\label{thm:U}
Let $N,K\ge1$, $h=1/N$, and let $a_{i,j}$ $(0\le i\le N,\ 0\le j<N)$ and $f_0,\dots,f_K$ be real
numbers such that
\begin{enumerate}
\item[\textup{(U1)}] $a_{0,j}\le0$ and $a_{N,j}\ge1$ for all $j$;
\item[\textup{(U2)}] $(a_{i+1,j}-a_{i,j})+(a_{j+1,i}-a_{j,i})\le 3h$ for all $0\le i,j<N$;
\item[\textup{(U3)}] $f_0=0$, $f_1\ge0$ and $f_{k+1}-2f_k+f_{k-1}\ge0$ for $0<k<K$.
\end{enumerate}
Put $z_{i,j}=\max_{0\le k\le K}(a_{i,j}\,k/K-f_k)$. Then every symmetric auction that is Bayesian
incentive compatible and interim individually rational has revenue at most
\[
4\Bigl[h^2\sum_{j=0}^{N-1}\Bigl(\tfrac12 z_{0,j}+\sum_{i=1}^{N-1}z_{i,j}+\tfrac12 z_{N,j}\Bigr)
+\frac1K\Bigl(\sum_{k=1}^{K-1}f_k+\tfrac12 f_K\Bigr)\Bigr].
\]
\end{theorem}
\begin{proof}
Let $u$ be the interim utility; it is convex, nonnegative and Lipschitz with
$\nabla u\in[0,1]^2$, and the revenue is $2\int_X(x\cdot\nabla u-u)$.

\emph{Step 1.} Integration by parts gives
$\int_X x\cdot\nabla u=\int_0^1u(1,x_2)\dd x_2+\int_0^1u(x_1,1)\dd x_1-2\int_Xu$.

\emph{Step 2.} Let $c_1$ be the function which on the cell $[ih,(i+1)h]\times[jh,(j+1)h)$ is
linear in $x_1$ with the values $a_{i,j}$ and $a_{i+1,j}$ at the two ends and does not depend on
$x_2$, and let $c_2(x_1,x_2)=c_1(x_2,x_1)$. On each cell $c=(c_1,c_2)$ is affine with divergence
$[(a_{i+1,j}-a_{i,j})+(a_{j+1,i}-a_{j,i})]/h\le3$, and the normal component of $c$ is continuous
across interior cell boundaries. Integrating by parts cell by cell,
\[
\int_X\nabla u\cdot c=\int_{x_1=1}uc_1-\int_{x_1=0}uc_1+\int_{x_2=1}uc_2-\int_{x_2=0}uc_2
-\int_Xu\,\mathrm{div}\,c .
\]

\emph{Step 3.} Subtracting,
$\int_X(x\cdot\nabla u-u)-\int_X\nabla u\cdot c
=\int_{x_1=1}u(1-c_1)+\int_{x_2=1}u(1-c_2)+\int_{x_1=0}uc_1+\int_{x_2=0}uc_2
+\int_Xu(\mathrm{div}\,c-3)\le0$, by $u\ge0$, (U1) and (U2).

\emph{Step 4.} Let $\varphi$ be the piecewise-linear function on $[0,1]$ with
$\varphi(k/K)=f_k$. By (U3) it is convex and nondecreasing with $\varphi(0)=0$, and
$\varphi(s)=\sum_k m_k(s-k/K)^+$ with $m_k\ge0$. With
$\varphi^*(\gamma)=\max_{s\in[0,1]}(\gamma s-\varphi(s))$ we have
$c_i\,\partial_iu\le\varphi(\partial_iu)+\varphi^*(c_i)$ pointwise.

\emph{Step 5.} By \eqref{eq:thr} and the representation of $\varphi$,
$\int_X\varphi(\partial_iu)\le\int_0^1\varphi=\frac1K(\sum_{k=1}^{K-1}f_k+\frac12f_K)$.

\emph{Step 6.} $\varphi^*$ is convex and $c_1$ is linear in $x_1$ on each cell, so the integral of
$\varphi^*(c_1)$ over a cell is at most $h^2$ times the mean of its values at the two ends; and
$\varphi^*(\gamma)=\max_k(\gamma k/K-f_k)$ because $s\mapsto\gamma s-\varphi(s)$ is concave and
piecewise linear. Summing over cells gives the first bracket; $\int\varphi^*(c_2)$ is the same
number.

\emph{Step 7.} Revenue $=2\int(x\cdot\nabla u-u)\le2\int(c_1\partial_1u+c_2\partial_2u)
\le 4[\int_X\varphi^*(c_1)+\int_0^1\varphi]$.
\end{proof}

The theorem is stated on the continuum: no passage from a grid of types to the continuum is
involved. Convexity of $u$ is not used. With $N=K=32$ and rational data with denominator
$10^{10}$ the bound evaluates to an exact rational below $\UbicRT$; this was the upper bound of
Theorem~\ref{thm:bracket} up to version~1.4. The data were found by solving, in floating point,
the linear programme that minimises the bound subject to (U1)--(U3), and then rounding and
repairing; the verifier only checks (U1)--(U3) and evaluates the formula. As tests of the method,
the same programme with the supply terms removed reproduces the one-bidder optimum
$(12+2\sqrt2)/27$ of \cite{MV06}, and its one-item version reproduces Myerson's $5/12$.

\paragraph{A field of order one (new in version 1.5).} The field of Theorem~\ref{thm:U} is linear
in $x_1$ and constant in $x_2$ on each cell. Letting it be quadratic in $x_1$ and linear in $x_2$
gives a sharper bound at the same grid size. On the cell
$Q_{ij}=[ih,(i+1)h]\times[jh,(j+1)h]$ write $t=(x_1-ih)/h$ and $s=(x_2-jh)/h$, and use the
Bernstein polynomials $B^2_0(t)=(1-t)^2$, $B^2_1(t)=2t(1-t)$, $B^2_2(t)=t^2$ and $B^1_0(s)=1-s$,
$B^1_1(s)=s$.

\begin{theorem}\label{thm:U1}
Let $N,K\ge1$, $h=1/N$, and let $b_{ij}(\alpha,\beta)$ $(0\le i,j<N,\ \alpha\in\{0,1,2\},\
\beta\in\{0,1\})$ and $f_0,\dots,f_K$ be real numbers such that
\begin{enumerate}
\item[\textup{(R0)}] $b_{i-1,j}(2,\beta)=b_{ij}(0,\beta)$ for $1\le i<N$ and all $j,\beta$;
\item[\textup{(R1)}] $b_{0j}(0,\beta)\le0$ and $b_{N-1,j}(2,\beta)\ge1$ for all $j,\beta$;
\item[\textup{(R2)}] $d_{ij}(\alpha,\beta)+d_{ji}(\beta,\alpha)\le3$ for all $i,j$ and
$\alpha,\beta\in\{0,1\}$, where $d_{ij}(\alpha,\beta)=2N\bigl(b_{ij}(\alpha+1,\beta)-b_{ij}(\alpha,\beta)\bigr)$;
\item[\textup{(U3)}] $f_0=0$, $f_1\ge0$ and $f_{k+1}-2f_k+f_{k-1}\ge0$ for $0<k<K$.
\end{enumerate}
Put $z(\gamma)=\max_{0\le k\le K}(\gamma\,k/K-f_k)$. Then every symmetric auction that is Bayesian
incentive compatible and interim individually rational has revenue at most
\[
4\Bigl[\frac{1}{6N^2}\sum_{i,j=0}^{N-1}\ \sum_{\alpha=0}^{2}\sum_{\beta=0}^{1}z\bigl(b_{ij}(\alpha,\beta)\bigr)
+\frac1K\Bigl(\sum_{k=1}^{K-1}f_k+\tfrac12 f_K\Bigr)\Bigr].
\]
\end{theorem}
The bound therefore holds for every auction feasible for (B): such an auction is Bayesian
incentive compatible and interim individually rational, and averaging it with its mirror image
keeps the revenue (Section~\ref{sec:model}).

\begin{proof}
On $Q_{ij}$ let $c_1(x)=\sum_{\alpha,\beta}b_{ij}(\alpha,\beta)B^2_\alpha(t)B^1_\beta(s)$, and let
$c_2(x_1,x_2)=c_1(x_2,x_1)$. Steps 1, 4, 5 and 7 are those of the proof of
Theorem~\ref{thm:U}; Steps 2, 3 and 6 change as follows.

\emph{Step 2.} On each cell $c$ is a polynomial, so integration by parts holds cell by cell for
the Lipschitz function $u$. The interior boundary terms cancel because the normal component of $c$
is continuous. On a vertical line $x_1=ih$ inside row $j$ the normal component is $c_1$; from the
left cell it equals $\sum_\beta b_{i-1,j}(2,\beta)B^1_\beta(s)$, from the right cell
$\sum_\beta b_{ij}(0,\beta)B^1_\beta(s)$, and these agree by (R0). On a horizontal line $x_2=jh$
the normal component is $c_2(x_1,jh)=c_1(jh,x_1)$, the trace of $c_1$ on the vertical line
$x_1=jh$, which is continuous by the same argument. The tangential components may jump. The
identity of Step~2 of Theorem~\ref{thm:U} follows.

\emph{Step 3.} On the side $x_1=0$, $c_1=\sum_\beta b_{0j}(0,\beta)B^1_\beta(s)$ is a convex
combination of numbers $\le0$, so $c_1\le0$; likewise $c_1\ge1$ on $x_1=1$, and by symmetry
$c_2\le0$ on $x_2=0$ and $c_2\ge1$ on $x_2=1$. On $Q_{ij}$, differentiating the Bernstein
polynomial of degree~2,
\[
\partial_1c_1=N\sum_{\alpha,\beta\in\{0,1\}}2\bigl(b_{ij}(\alpha+1,\beta)-b_{ij}(\alpha,\beta)\bigr)
B^1_\alpha(t)B^1_\beta(s).
\]
The value of $\partial_2c_2$ at $(x_1,x_2)$ is that of $\partial_1c_1$ at $(x_2,x_1)$, a point of
the cell $Q_{ji}$ at which the roles of $t$ and $s$ are exchanged. Hence on $Q_{ij}$
\[
\mathrm{div}\,c=\sum_{\alpha,\beta\in\{0,1\}}\bigl[d_{ij}(\alpha,\beta)+d_{ji}(\beta,\alpha)\bigr]
B^1_\alpha(t)B^1_\beta(s),
\]
a bilinear function whose coefficients are its values at the four corners. The weights are
nonnegative and sum to one, so $\mathrm{div}\,c\le3$ by (R2). The rest of Step~3 is unchanged.

\emph{Step 6.} On $Q_{ij}$, $c_1(x)$ is a convex combination of the six numbers
$b_{ij}(\alpha,\beta)$ with weights $B^2_\alpha(t)B^1_\beta(s)$. Since $\varphi^*$ is convex,
Jensen's inequality gives
\[
\varphi^*(c_1(x))\le\sum_{\alpha,\beta}B^2_\alpha(t)B^1_\beta(s)\,\varphi^*(b_{ij}(\alpha,\beta)).
\]
Integrating over the cell, with $\int_0^1B^2_\alpha=1/3$ and $\int_0^1B^1_\beta=1/2$, gives
\[
\int_{Q_{ij}}\varphi^*(c_1)\le\frac{h^2}{6}\sum_{\alpha,\beta}\varphi^*(b_{ij}(\alpha,\beta)),
\]
and $\varphi^*=z$ as in Step~6 of Theorem~\ref{thm:U}. The change of variables
$(x_1,x_2)\mapsto(x_2,x_1)$ gives $\int_X\varphi^*(c_2)=\int_X\varphi^*(c_1)$.
\end{proof}

Theorem~\ref{thm:U} is the special case in which $c_1$ is linear in $x_1$ and constant in $x_2$
on each cell; its Step~6 is then Jensen's inequality with weights $\frac12,\frac12$. As in
Theorem~\ref{thm:U}, the supply condition enters only through \eqref{eq:thr}, for the
piecewise-linear $\varphi$ of (U3).

\paragraph{The certificate.} With $N=64$, $K=128$ and data that are integers divided by
$D=10^{12}$, the bound of Theorem~\ref{thm:U1} evaluates exactly to
\[
\UbicExact=\UbicLong,
\]
which proves the upper bound $\OB\le\Ubic$ of Theorem~\ref{thm:bracket}. The coefficients are
stored cell by cell, so (R0) is checked as a list of equalities rather than built into the format.
The data were found by solving, in floating point, the linear programme that minimises the bound
subject to (R0)--(U3), with the rows defining $z$ generated as they became active and with (R2)
tightened to $\le3-10^{-7}$ so that rounding to rationals keeps (R2); the verifiers check (R2) as
stated (the largest left side is $3-9.984\times10^{-8}$) and evaluate $z$ exactly, the first as
the maximum over all $K+1$ nodes and the second by locating the maximising node from the slopes
of $f$. The tightening therefore does not enter the bound; it only makes the computed value
slightly worse.

\section{An upper bound for the dominant-strategy problem}\label{sec:stream}

The following inequality is the first layer of the certificate in \cite{Fang26} (``stream weak
duality''). We give its proof because it is the only property of that work that
Theorem~\ref{thm:sep} uses.

\begin{theorem}[Fang]\label{thm:stream}
Let $F^0(x,y)=\frac{3r^2-1}{2r^2}(x,y)$ with $r=\max(x,y)$, and for every opponent type
$w\in X$ let $G(\cdot\,;w)$ be a vector field on $X$ that is divergence free and has zero
normal component on the four sides, with $G$ jointly $C^1$ in $(v,w)\in X\times X$. Then every auction feasible for \textup{(D)}, even with
individual rationality required only in expectation over its own randomness, has revenue at most
\[
\int_{X\times X}\sum_{i=1,2}\max\bigl(0,\;F_i(v_1;v_2),\;F_i(v_2;v_1)\bigr)\dd v_1\dd v_2,
\qquad F(v;w)=F^0(v)+G(v;w).
\]
\end{theorem}
\begin{proof}
Fix a bidder and the other's report $w$. Her utility $u$ is convex and Lipschitz on $X$ with
gradient $a\in[0,1]^2$ (her allocation), $u(0)\ge0$, and her payment is $v\cdot\nabla u-u$.
Write $v=r\omega$ with $\omega$ on the two outer sides $\{\max(\omega_1,\omega_2)=1\}$ (total
length $2$) and $r\in[0,1]$; the area element is $r\dd r\dd\omega$. Then
$F^0\cdot\nabla u\;r=\frac{3r^2-1}{2}\frac{\mathrm d}{\mathrm dr}u(r\omega)$ and an integration by
parts in $r$ gives
$\int_XF^0\cdot\nabla u=\int_{\rm outer}u+u(0)-3\int_Xu$.
On the other hand $\int_X(v\cdot\nabla u-u)=\int_{\rm outer}u-3\int_Xu$ by the divergence
theorem. So the expected payment equals $\int_XF^0\cdot a-u(0)$. Moreover
$\int_XG\cdot\nabla u=0$ by the hypotheses on $G$. Hence the expected payment is at most
$\int_XF(v;w)\cdot a(v;w)\dd v$. Summing over the two bidders, integrating over the opponent,
and using $a_{1,i},a_{2,i}\ge0$, $a_{1,i}+a_{2,i}\le1$ gives the claim.
\end{proof}

\paragraph{The witness and its evaluation.} In \cite{Fang26}, $G=(\partial_y\psi,-\partial_x\psi)$
with $\psi=x(1-x)y(1-y)A(x,y,z,w)$, where $A$ is a polynomial of degree $4$ with $32$ rational
coefficients, antisymmetric under $(x,y,z,w)\mapsto(y,x,w,z)$. Any such $\psi$ satisfies the
hypotheses, and the antisymmetry makes the two items contribute equally, so that
\[
\OD\ \le\ 2\int_{[0,1]^4}\max\bigl(0,f(x,y,z,w),f(z,w,x,y)\bigr),\qquad
f=F^0_1(x,y)+\partial_y\psi(x,y,z,w).
\]
We take the $32$ coefficients as data, verify the hypotheses in exact arithmetic, and bound the
integral from above with two separately written programs of our own. In radial charts
$(x,y)=(s,st)$ or $(st,s)$ for both types the integrand, multiplied by the Jacobian, is the
maximum of $0$ and two polynomials on $[0,1]^4$. The first program writes them in Bernstein
form, rounds every coefficient and every subdivision average upward, and bounds the integral
over a box by its volume times the mean of $\max(0,\cdot,\cdot)$ of the coefficients; with
$60{,}004$ boxes and integer arithmetic it certifies $\OD\le\Ustream$. The second program,
written separately as a check, also uses Bernstein coefficients but works in floating point
with upward padding: where the coefficients decide which of the three terms is the maximum on a
box it integrates that polynomial exactly (the integral is the volume times the mean of the
coefficients), elsewhere it uses the same bound and bisects the boxes with the largest slack. With
$15{,}000$ bisections per chart it gives $\OD\le\Urecheck$.

\paragraph{Fang's own figures.} The following numbers are those reported in \cite{Fang26}, at
the commit cited there; they are upper bounds, quoted rounded upward as he rounds them, and none
of them was verified by us. The first three are in the table of the report of his version 4.6.2,
file \path{certificate/coordinated_primal_dual/source/V4_6_2_upper/REPORT.md}; the last is in
the report of his version~5 and in the main \texttt{README}. The archived bound of his
version~3 for this witness is $0.885758303$. A sharper integration of the same witness, in his
version 4.6.2, gives $0.884368577300$. This is below our $\Ustream$: his evaluation of the witness is sharper than
ours, and Theorem~\ref{thm:sep} rests on $\Ustream$ only because that is the evaluation we
computed and checked ourselves. He then changes the construction (conditional screening bounds
and four nonlocal incentive-compatibility cycles), which gives $0.882923053259$, and further
arguments in his version~5 give his final bound $0.882351585489$.

\section{The separation}\label{sec:sep}

\begin{center}
\small
\begin{tabular}{lll}
\toprule
Lower bound for $\OB$ & Upper bound for $\OD$ & Difference $\ge$\\
\midrule
$\Lmenu$ (167 pieces) & $\Ustream$ (Thm.~\ref{thm:stream}, our evaluation) & $\GapOwn$\\
$\Lfine$ (625 pieces) & $\Ustream$ & $\GapOwnFine$\\
$\Lpl$ (538 pieces) & $\Ustream$ & $\GapOwnPl$\\
$\Lbest$ (1119 pieces) & $\Ustream$ & $\GapOwnBest$\\
\midrule
$\Lbest$ & $0.89195$ (bound $\Ujpw$ printed in \cite{JPW26}; see text) & $\GapJpwRound$\\
$\Lbest$ & $0.882351585\ldots$ (claimed in \cite{Fang26}, unverified) & $\GapFangBest$\\
\bottomrule
\end{tabular}
\end{center}

The first four lines prove Theorem~\ref{thm:sep}. In each of them the lower bound is an exact
rational, truncated, and the upper bound is an exact rational, rounded up. The participation
requirement is the same on both sides by Proposition~\ref{prop:E}.

The fifth line compares our best auction with the upper bound published in \cite{JPW26}. That
bound is printed as $\Ujpw$; the largest number that rounds to this value is $0.89195$, and our
lower bound exceeds it by $\GapJpwRound$. So the separation also follows from our lower bound
and the published bound alone, without any object from \cite{Fang26}. The status of this line is
different from that of the first four: the bound of \cite{JPW26} is published, but we did not
recompute or verify it. The sixth line is conditional on an unreviewed preprint; its difference
is computed against Fang's headline bound $0.882352$, rounded up.

The upper bound $\Ubic$ for $\OB$ plays no role in the separation. It shows that the best
auction of Section~\ref{sec:lower} is within $\Width$ of the best Bayesian revenue.

\section{Reconciliation with a published numerical value}\label{sec:kstz}

Kolesnikov et al.\ \cite{KSTZ22} consider exactly problem (B) with interim participation, in the
reduced form of Lemma~\ref{lem:reduced}, and report that for two bidders the optimal mechanism
``increases the revenue by $5.7\%$'' over selling separately, that is, about $\Rkstz$. Our
certified auction earns more than that, and it is a feasible point of their continuum problem.
There is no conflict with their theorems. Their numerical scheme (their Appendix~E.2) replaces
the majorising distribution $U[0,1]$ of the supply constraint by $M$ buckets, with atoms at the
bucket means; this restricts the feasible set, and their Proposition~18 bounds the resulting
loss, under the conditions stated there, by a term of order $M^{-2}$. Imposing the same restriction in the linear programme of
Section~\ref{sec:upper} gives, in floating point:

\begin{center}
\begin{tabular}{lcccccccc}
\toprule
$M$ & 3 & 4 & 5 & 6 & 8 & 12 & 24 & no restriction\\
\midrule
value & 0.8556 & 0.8738 & 0.8805--0.8808 & 0.8851 & 0.8892 & 0.8922 & 0.8941 & 0.8950\\
\bottomrule
\end{tabular}
\end{center}

These values are computed on the type grid $N=24$ (program \texttt{repro\_levels.py}); they are
the values of the dual programme at that resolution, comparable with one another but not with
Theorem~\ref{thm:bracket}, which is why the last entry exceeds $\Ubic$. The value for $M=5$
agrees with theirs to the printed precision, and no other $M$ does. Their
paper does not state the number of buckets used, so that it was five is our inference. Jiang,
Parkes and Wang \cite{JPW26} had already noted that these numerics are neither a rigorous upper
nor a rigorous lower bound for the continuum.

\section{Verification, status and what is not established}\label{sec:verify}

\paragraph{Files.} The folder \texttt{verification/} of the accompanying repository contains
the certificates and one command per theorem (see its \texttt{README}). Its subfolder
\texttt{programs\_A} holds the certificates, the programs that found them and their verifiers;
\texttt{programs\_B} holds a second set of programs written independently of the first.
{\small
\begin{itemize}
\item Theorem~\ref{thm:L}. Certificates (menu, cells, areas and revenue as exact rationals):\\
\texttt{cert\_lower\_N16.json}, \texttt{cert\_lower\_N32\_s9992.json},
\texttt{cert\_lower\_PL24b\_s.json}, and (new) \texttt{cert\_lower\_env32.json}.\\
Verifier: \texttt{verify\_lower.py}.\\
A second, independently written verifier: \texttt{verify\_cert.py}.\\
Explicit allocation rules: \texttt{expost\_rule.json}, \texttt{expost\_rule\_N32.json},\\
\texttt{expost\_rule\_PL24b.json}, \texttt{expost\_rule\_env32.json}, built by \texttt{exact\_expost.py}.
\item Theorem~\ref{thm:U}. Certificate: \texttt{cert\_upper\_N32.json}.\\
Verifier: \texttt{verify\_upper.py}. Second verifier: \texttt{verify\_upper\_own.py}.
\item Theorem~\ref{thm:U1} (new). Certificate: \texttt{cert\_upper\_rt1\_N64.json}.\\
Verifier: \texttt{verify\_rt1.py}. Second verifier: \texttt{verify\_rt1\_own.py}.
\item Theorem~\ref{thm:stream} and the bound $\OD\le\Ustream$. Data from \cite{Fang26}:
\texttt{fang\_stream\_manifest.json}.\\
Evaluation: \texttt{stream\_check.py}, with result \texttt{stream\_bound.json}.\\
Separate re-evaluation: \texttt{stream\_recheck.py}.
\end{itemize}}

\paragraph{Status of each claim.}
\begin{itemize}
\item Lower bounds $\Lmenu$, $\Lfine$, $\Lpl$ and $\Lbest$: certified by exact rational
arithmetic; each certificate verified by two programs written independently of each other; the
explicit allocation rule built by exact maximum flow and re-checked exactly for all four menus,
so that Theorem~\ref{thm:L} does not rely on Border's theorem.
\item Upper bounds $\UbicRT$ (Theorem~\ref{thm:U}) and $\Ubic$ (Theorem~\ref{thm:U1}): certified
by exact rational arithmetic and two independent verifiers each; the proofs are given above.
\item The two bounds new in version 1.5, $\Lbest$ and $\Ubic$, and the proof of
Theorem~\ref{thm:U1} were checked once more, with AI assistance and with two further checking
programs written from the statements alone. One recomputes every cell of the
fourth menu against all pieces, the areas, the revenue, the supply condition for every $t$ and
the allocation rules; the other checks (R0)--(U3) and evaluates the bound of
Theorem~\ref{thm:U1}, and also tests the divergence of the field at $20{,}000$ random rational
points. Both reproduce the exact rationals of the certificates; these two programs are not in
the verification package. This further check did not run our verifiers or the maximum-flow
program (it checked the rule files they produced), did not re-verify the certificates of
version~1.4, and did not examine how the certificates were found.
\item Bound $\OD\le\Ustream$: the duality inequality is proved above; the hypotheses on the
witness are checked exactly; the integral bound is computed in exact integer arithmetic with
upward rounding by one program ($\Ustream$), and re-evaluated by a second, separately written
program in floating point with upward padding ($\Urecheck$).
\item Proposition~\ref{prop:E}: proved above.
\item The explanation of the value $\Rkstz$: a floating-point reproduction and an inference.
\item External, not verified by us: the bound $0.882352$ of \cite{Fang26} (an unreviewed preprint
with a public certificate), the bound $\Ujpw$ of \cite{JPW26}, and the statements of
\cite{Butler26} quoted in the introduction.
\end{itemize}

\paragraph{Not established.}
\begin{itemize}
\item The exact value of $\OB$, and the optimal Bayesian auction itself: the menus are numerical
objects with $167$ to $1119$ pieces, and no characterisation of the optimal mechanism is claimed
or suggested. In our floating-point computations both bounds approach each other only slowly as
the grids are refined (roughly in proportion to $1/N$), so the bracket is not expected to narrow
much further with these methods on ordinary hardware; no estimate of $\OB$ inside the bracket is
claimed.
\item A machine-checked proof: the proofs in this note are written out, and the
certificates are checked by exact-arithmetic programs; no proof assistant was used.
\item The exact value of $\OD$, which remains the open problem.
\item A separation in which every object is ours: the dominant-strategy side uses either Fang's
witness, evaluated by us, or the published number of \cite{JPW26}, not verified by us.
\item The second evaluation of the bound for $\OD$ ($\Urecheck$) is in floating point with
padding, without directed rounding; only the first ($\Ustream$) is exact.
\item Review: the proofs and programs have been checked with AI assistance and by
independently written programs only; the results have not yet been peer reviewed.
\item Priority for the separation: the strict separation for this instance was certified
earlier in \cite{Butler26}, whose files of 26 November 2026 precede version~1.0 of this
note.
\item Novelty of the bracket: we did not find an earlier certified upper bound for $\OB$. The
closest works are \cite{Butler26} and \cite{KSTZ22}, compared with this note in the introduction
and in Section~\ref{sec:kstz}; the other related works are \cite{Yao17}, \cite{Zuo17},
\cite{TW17}, \cite{LLW26}, \cite{JPW26} and \cite{Fang26}.
\end{itemize}

\paragraph{How this work was carried out.} The modeling work in this paper was carried out by the author with
the use of the AI system Claude (Anthropic) and his own tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step
guidance. The author chose the problem, directed the work at each stage, decided which results
to pursue and set the standards of verification. Under that direction the AI
system was used to derive and check proofs, to write the programs, to run the computations and
to draft the text. Each certificate was re-verified
by an independently written program, and every proof was checked step by step a second time
with AI assistance; these checks relied on the same AI system and may therefore share blind
spots. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The author is responsible for the content and for any errors. The results have not yet
been peer reviewed.

\paragraph{Acknowledgement.} The author thanks Jiarui Fang for reading version 1.0 and for two
corrections, on the slack of the supply condition (Section~\ref{sec:lower}) and on the history
of the bounds in his repository (Section~\ref{sec:stream}).
The author also thanks D.~C.~Parkes, T.~Wang and Y.~Jiang for pointing to Yao's explicit result for the two-interval family and to the work of Cai, Devanur and Weinberg; they have not checked the results of this note.

\paragraph{Changes in version 1.5 (3 December 2026).} The bracket for $\OB$ is narrower: it
was $[\Lpl,\,\UbicRT]$ and is now $[\Lbest,\,\Ubic]$, about six times narrower. New are
Theorem~\ref{thm:U1} with its proof and certificate (Section~\ref{sec:upper}); a fourth menu in
Theorem~\ref{thm:L}, with a description of how it was found and its least supply slack
(Section~\ref{sec:lower}); the corresponding lines of the abstract, of
Theorem~\ref{thm:bracket} and of the introduction (the width of the bracket, the ratio to
$\Rsep$, and the two conditional comparisons, now $\GapFangBest$ and $\GapJpwRound$); the
sentence after Theorem~\ref{thm:U}, which now says that its certificate gave the upper bound up
to version~1.4; a line in the table of Section~\ref{sec:sep}, whose differences in the last two lines
are recomputed from the new lower bound (Theorem~\ref{thm:sep} now states $\GapOwnBest$ instead
of $\GapOwnPl$); new files in the verification package; and entries in the lists of
Section~\ref{sec:verify}. The paragraph ``Earlier certification of the separation'' is unchanged;
its numbers for this note now refer to the new bounds. Nothing of version~1.4 has been withdrawn:
its theorems and certificates are unchanged. Four programs of the verification package
(\texttt{verify\_lower.py}, \texttt{verify\_cert.py}, \texttt{exact\_expost.py} and
\texttt{flow\_check.py}) gain one line that lifts Python's limit on the length of integer
strings, which the new certificate needs; the line does not affect what they compute.

\paragraph{Changes in version 1.4 (2 December 2026).} The note now cites the public repository
of J.~Butler \cite{Butler26}, which certified the strict separation for this instance before
version~1.0 of this note, and states what this note adds to it: in the abstract, in a new
paragraph of the introduction (``Earlier certification of the separation''), in the paragraph on
related work and in the lists of external statements and of what is not established; a
bibliography entry is added. No theorem, bound, certificate, proof or program has changed.

\paragraph{Changes in version 1.3 (30 November 2026).} The paragraph on related work now states
Yao's explicit result for the uniform distribution on two intervals, where it said ``for large
$a$'', and cites Cai, Devanur and Weinberg \cite{CDW21}; the acknowledgement has one more
sentence. No theorem, bound, certificate, proof or program has changed.

\paragraph{Change in version 1.2 (30 November 2026).} Only the wording of the paragraph
``How this work was carried out'' has changed.

\paragraph{Changes since version 1.0 (28 November 2026).} (i) Section~\ref{sec:lower}: version
1.0 said that the least slack in \eqref{eq:thr} on $[0,1)$ was $1.986\times10^{-4}$,
$6.2\times10^{-6}$ and $5.9\times10^{-6}$ for the three menus. That was wrong as stated: the
slack tends to zero as $t\to1$. The three numbers are its minimum up to the largest allocation
probability, and the sentence now says so. (ii) Section~\ref{sec:stream}: the account of Fang's
own bounds is corrected and completed; in particular his evaluation of the witness that we use
is sharper than ours. (iii) The acknowledgement is new. (iv) Verification package: one output
label of \texttt{verify\_cert.py} is corrected in the same sense as (i), and the program
\texttt{slack\_profile.py} is added. No theorem, bound, certificate or proof has changed.

% Volume, pages and year of Border91, DDT17, GK18, MV06, RC98 and Yao17 were checked against the reference
% lists of KSTZ22, JPW26 and LLW26 (not against the publishers' pages).

\end{document}